\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
\hypersetup{
 pdftitle={A quantum Fourier transform over S\_n in \~O(n\textasciicircum(3/2)) gates},
 pdfkeywords={symmetric group, quantum Fourier transform, Young tableaux, exterior powers}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\F}{\mathcal F}
\newcommand{\softO}{\widetilde O}
\newcommand{\eps}{\epsilon}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\inv}{\operatorname{inv}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\SYT}{\operatorname{SYT}}
\newcommand{\cH}{\mathrm H}
\newcommand{\cV}{\mathrm V}

\newcommand{\poly}{\operatorname{poly}}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\title{A quantum Fourier transform over $S_n$ in $\widetilde{O}(n^{3/2})$ gates}
\author{}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We give a circuit for the quantum Fourier transform over $S_n$ in
Young's orthogonal basis using $O(n^{3/2}\log^7(n/\epsilon))$
Clifford+$T$ gates and $O(n\log^6(n/\epsilon))$ qubits at diamond
norm error $\epsilon$. For fixed error, this reduces the gate exponent
from $5/2$ to $3/2$. The earlier circuit of Rajakumar, Rathore, and
Zhou has a sharper space bound of $(3/2)n\log_2 n+O(n)$ qubits.
Our construction groups positions and images of a permutation
simultaneously. At a crossing, one set of letters transforms by the
trivial character and the other by the sign character. We show that
the change of basis is an exterior power of a weighted Cauchy
matrix. The one-particle transforms share the
computation of the weights and the routing of their lookup requests.
To bound the cost of restoring both tableau indices, we also give a
circuit for permuting a short interval of labels in a much larger
tableau. The gate count includes all data access.
\end{abstract}

\section{Introduction}

At the $S_{m-1}\subset S_m$ step of the algorithm of Beals~\cite{beals},
the image $j$ of the new letter selects a coset representative. The
circuit then has to erase $j$. Rajakumar, Rathore, and Zhou~\cite[Theorem~1.1
and \S4]{rrz} do this in $\Theta(\sqrt m)$ rounds of oblivious amplitude
amplification, each costing $\softO(m)$ gates. Summing over $m$ gives
$\softO(n^{5/2})$.

Suppose for a moment that we could erase $j$ for free. There would
still be $m-1$ controlled adjacent transpositions at step $m$, or
$\binom n2$ altogether. This suggests inserting several letters at a
time. Since replacing a permutation by its inverse just exchanges the
two tableau indices, it makes sense to try this on both sides.

Write $\SYT(\lambda)$ for the standard tableaux of shape $\lambda$,
and $\rho_\lambda$ for Young's real orthogonal representation of degree
$d_\lambda=|\SYT(\lambda)|$. Our convention is
\begin{equation}\label{eq:fourier}
 \F_n\ket g=\sum_{\lambda\vdash n}\sqrt{\frac{d_\lambda}{n!}}
       \sum_{P,Q\in\SYT(\lambda)}\rho_\lambda(g)_{P,Q}\ket{\lambda,P,Q}.
\end{equation}
The input is a permutation in one-line notation. A tableau is the list
of box coordinates in label order. In particular a subinterval of the
list is a standard filling of a skew diagram.

\begin{theorem}\label{thm:main}
Let $n\ge1$, $0<\eps\le1/2$, and
$D=2+\cl{\log_2(n+1)}+\cl{\log_2(1/\eps)}$.
There is a uniform circuit for \eqref{eq:fourier} with
\[
  O(n^{3/2}D^7)\ \text{Clifford+$T$ gates}
  \qquad\text{and}\qquad O(nD^6)\ \text{live qubits}.
\]
On the valid input subspace its isometry, including all work registers,
is within $\eps/2$ in operator norm of the ideal isometry with clean
workspace. The channel obtained by discarding workspace is within
$\eps$ in diamond norm. The adjoint has the corresponding guarantees
on the ideal output subspace.
\end{theorem}

We allow gates between arbitrary pairs of qubits and charge for all
data access, including access to a table in superposition. Tildes hide
fixed powers of $D$.

\paragraph{Comparison with previous work.}
We count elementary gates for time and peak live qubits for space,
including data and scratch registers. Table~\ref{tab:costs} concerns
the full transform~\eqref{eq:fourier} on $n!$ inputs. The quantum
character transform~\cite{qct,rz} acts on the smaller space of class
functions, of dimension equal to the number of partitions of $n$.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
Construction and source of bound & Gates & Total qubits\\
\midrule
Kawano--Sekigawa, revised~\cite[Thm.~1.2]{bgo}
 & $\softO(n^{7/2})$ & $\softO(n^{3/2})$\\
Beals, optimized~\cite[Thm.~1.1]{bgo}
 & $\softO(n^3)$ & $\softO(n^{3/2})$\\
Rajakumar--Rathore--Zhou~\cite[Thm.~1.1]{rrz}
 & $\softO(n^{5/2})$ & $\tfrac32 n\log_2 n+O(n)$\\
This work, Theorem~\ref{thm:main}
 & $O(n^{3/2}\log^7 n)$ & $O(n\log^6 n)$\\
\bottomrule
\end{tabular*}
\caption{Upper bounds for the full $S_n$ Fourier transform at fixed
or inverse-polynomial error. The first three rows count one- and
two-qubit gates. The last row includes synthesis over Clifford+$T$.
Each row uses the register encoding of the cited construction.}
\label{tab:costs}
\end{table}

Bruinsma, Grinko, and Ozols~\cite[\S1.1 and \S6]{bgo} give both of
the first two bounds. They count the elementary gates in a corrected
version of the Kawano--Sekigawa circuit~\cite{ks13,ks}. For Beals's
algorithm, their choice of coset representatives reduces the
$\softO(n^4)$ bound from the general analysis of Moore, Rockmore, and
Russell~\cite{mrr} to $\softO(n^3)$. The table gives the qubit bounds
as stated. Rajakumar, Rathore, and Zhou~\cite[\S1.1]{rrz} point out
that the $\softO(m)$-qubit induction step~\cite[Lemma~4.5]{bgo}
suggests $\softO(n)$ qubits may suffice for the second circuit.

For general $\eps$, Rajakumar, Rathore, and Zhou bound the gate count
by $O(n^{5/2}\poly(D))$ and the qubit count by
$\tfrac32 n\log_2 n+O(n)+\poly(D)$~\cite[Theorem~1.1 and Appendix~B]{rrz}.
They store one tableau by contents and the other by ranks among
removable boxes. Their error is in operator norm. Taking it to be
$\eps/2$ gives diamond norm error at most $\eps$ by the argument in
Section~\ref{sec:precision}. Bruinsma, Grinko, and Ozols use diamond
norm directly~\cite[\S6]{bgo}.

Compared with~\cite{rrz} at fixed error, we save a factor of $n$ up
to logarithms in the gate bound and lose a factor of $\log^5 n$ in
the qubit bound. Encoding the input alone requires
$\cl{\log_2(n!)}=n\log_2 n-O(n)$ qubits. These bounds give little
guidance about a crossover in practice. The proof in
Section~\ref{sec:contract} uses $2^{70}$ subdivisions.

\paragraph{A square example.}
Take $b$ rows and $b$ columns of the permutation matrix. For the moment
suppose $b=d^2$ and both local representations have shape $(d^d)$.
Use a row-reading tableau on one side and a column-reading tableau on
the other. Each side now consists of $d$ sets of size $d$. Within a set,
transpositions act by $+1$ on the first side and $-1$ on the second.
How many ones can occur in a submatrix indexed by a pair of sets?
If $g(i)=a$ and $g(i')=a'$ are two such ones, then
\[
                       (a\,a')\,g\,(i\,i')=g .
\]
The two transpositions together reverse the sign of the coefficient of
$g$, so that coefficient vanishes. One bit per pair of sets suffices.
Given the bits, the characters determine the superposition over placements.
Thus $b^2$ individual cells become $d^2=b$ larger cells.

For a fixed number of blocks per axis the same count, once extended
to arbitrary shapes, gives $O(n)$ cells. Each costs $\softO(\sqrt n)$
gates because the relevant one-particle labels come from corners of
a diagram of at most $n$ boxes. The more delicate question is whether
the savings survive the changes of tableau. First, why do we get to
choose the tableaux at all?

\begin{lemma}[Changing an index]\label{lem:index}
Let $D_0$ be a unitary representation of $S_a$ and $J$ an isometric
copy of $\rho_\mu$ in it. The isometry
\[
  E=\left(\F_a\otimes I\right)\frac{1}{\sqrt{a!}}
        \sum_{\pi\in S_a}\ket\pi\otimes D_0(\pi)
\]
satisfies
\begin{equation}\label{eq:extract}
 E J\ket t=d_\mu^{-1/2}\sum_u\ket{\mu,u,t}\otimes J\ket u .
\end{equation}
Consequently a prescribed change of tableau within a shape can be made
simultaneously in all copies using $E$ and $E^\dagger$.
\end{lemma}
\begin{proof}
Substitution of \eqref{eq:fourier} gives \eqref{eq:extract} by real Schur
orthogonality. Copy the shape, save $t$, insert a prescribed tableau of
that shape, and apply $E^\dagger$. The state just before the adjoint is
in the image of $E$. To change between known tableaux one may simply
exchange their names in the last index. If $T$ intertwines the old
and new actions after identifying the transported labels, then
$E_{\rm new}T=(I\otimes T)E_{\rm old}$ term by term. Thus the same
formula holds with $J$ replaced by $TJ$, even for entangled
multiplicity spaces.
\end{proof}

This is Harrow's generalized phase estimation identity
\cite[Eq.~(8.7)]{harrow}, with the two Fourier indices interchanged
by convention. The two actions on the input, $g\mapsto ag$ and
$g\mapsto gb^{-1}$, become $\rho_\lambda(a)$ on $P$ and
$\rho_\lambda(b)$ on $Q$. Index changes therefore call smaller Fourier
transforms and, on the output side, controlled permutations of tableau
labels. For $b$ labels in an ambient diagram of size $O(N)$, the
useful bound will be $\softO(b\sqrt N\,(b/N)^{1/5})$. Splitting
the interval into $M$ pieces saves a factor $M^{1/5}$ in the sum of
the smaller bounds. That factor pays for using the changes repeatedly.

\paragraph{Outline.}
The starting point is the one-letter embedding matrix of Bruinsma,
Grinko, and Ozols~\cite[Definition~5.16]{bgo}, from their treatment
of the Kawano--Sekigawa recursion by Mackey theory. For the general
induction framework see~\cite{toolbox}.
Sections~\ref{sec:grid}--\ref{sec:ribbon} derive two different minor
formulas. In the first the two neighboring shapes are fixed. In the
second it is the endpoints of a skew tableau that are fixed.
Section~\ref{sec:compile} gives the common circuit. Only the
one-particle maps are amplified. Sections~\ref{sec:bands}
and~\ref{sec:actions} construct the recursion, and Section~\ref{sec:cost}
counts its calls, routing, and precision. The mathematical identities
use exact real matrices throughout.

\section{Induction on a grid}\label{sec:grid}

The layout is that of a growth diagram in the sense of Fomin~\cite{fomin}.
Here each local rule is a change of orthonormal basis, so that paths
with different intermediate shapes can interfere. Rows index images
and columns index positions. A one in the permutation matrix will be
called a match. The coordinate of a box in row $i$ and
column $j$ is $(i,j)$, and its content is $j-i$. We use the branching
rule, the hook formula, and the Young--Jucys--Murphy eigenvalues in
their usual conventions \cite{vo,sagan}. In particular, on two
successive contents $p,q$, the adjacent transposition has diagonal
entry $1/(q-p)$ and off-diagonal entry $\sqrt{1-(q-p)^{-2}}$ when
the other order is legal. All off-diagonal entries are nonnegative.
The same matrices act on a skew interval, independently of the filling
before it.

\subsection{One letter on each side}\label{sec:single}

For two finite strictly interlacing lists define
\begin{equation}\label{eq:cauchy}
 f(z)=\frac{\prod_{y\in Y}(z-y)}{\prod_{x\in X}(z-x)},\qquad
 \alpha_x^2=\Res_{z=x} f(z),\quad \beta_y^2=-1/f'(y),\qquad
 A_{xy}=\frac{\alpha_x\beta_y}{x-y}.
\end{equation}
Use positive square roots. There are two cases, written in increasing
order.
\begin{align*}
 &x_1<y_1<x_2<\cdots<y_{K-1}<x_K
       &&\text{with one further column } A_{x*}=\alpha_x,\\
 &y_1<x_1<y_2<\cdots<y_K<x_K
       &&\text{with no further column.}
\end{align*}
In either case $A$ is orthogonal. Indeed $f(z)$ is a constant plus
$\sum_x\alpha_x^2/(z-x)$. Take divided differences at its zeros and
differentiate at a single zero. In the first case the constant is zero
and $\sum_x\alpha_x^2=1$. We order finite labels increasingly and put
$*$ last. Lists indexed instead by diagram rows will be decreasing.

For a partition $\nu$, take $X$ and $Y$ to be the addable and removable
contents, respectively. Write $f_\nu$ for $f$. Its residues are
Kerov's transition probabilities \cite[Lemma~4.3, Eq.~(4.4)]{kerov}.
With $l\ge\ell(\nu)$,
\begin{equation}\label{eq:hook}
 f_\nu(z)=\frac{\prod_{i=1}^l(z-\nu_i+i)}
                  {\prod_{i=1}^{l+1}(z-\nu_i-1+i)},\quad
 \alpha_\nu(q)^2=\frac{d_{\nu+q}}{(|\nu|+1)d_\nu},\quad
 \beta_\nu(p)^2=\frac{|\nu|d_{\nu-p}}{d_\nu}.
\end{equation}
Here $\nu+q$ or $\nu-p$ uses the unique box of that content at the
indicated corner. Cancel equal factors for the first equality. The
remaining two follow by taking the ratio in
$d_\nu=|\nu|!\prod_{i<j}(a_i-a_j)/\prod_i a_i!$ with
$a_i=\nu_i+l-i$ and enough zero rows. In particular
\begin{equation}\label{eq:update}
 \frac{f_{\nu+q}(z)}{f_\nu(z)}
   =\frac{(z-q)^2}{(z-q-1)(z-q+1)} .
\end{equation}

A cut is the southeast boundary of a northwest-closed set of cells.
It carries the matching still to be processed, and a path of partitions
from one empty endpoint to the other. At the start both coordinate
axes are empty paths. At the end the bottom and right edges record
the two standard tableaux in \eqref{eq:fourier}. A row step read downwards or a
column step read rightwards adds a box unless its position is still
matched, in which case it is flat. Each vertex has as many boxes as
there are processed matches in its northwest rectangle. Only the current
path is retained. At an available cell the local operation is
\begin{equation}\label{eq:valley}
 \begin{array}{ccc}
 \kappa &\longrightarrow&S\\
 \downarrow&s&\downarrow\\
 R&\longrightarrow&T
 \end{array}
 \qquad
 \ket{\kappa,s}\ \longmapsto\ \sum_T U_{T,(\kappa,s)}\ket T ,
\end{equation}
where $s$ records the match at the cell. The neighbors $R,S$ stay fixed.
If an endpoint is matched farther on, the flat step passes through
unchanged. Otherwise, when $R=S$, the input is either $*$ for a match
or the removable box $R/\kappa$, and the output is the addable box
$T/S$. Use \eqref{eq:cauchy} for $f_R$. When $R\ne S$ and both
steps are active the only possibility is $T=R\cup S$, with coefficient
$+1$. These coefficients are exactly the embedding operation
of~\cite[Eq.~(64) and Theorem~5.17]{bgo}, by \eqref{eq:hook}.

\begin{lemma}\label{lem:cut}
The completed sweep is \eqref{eq:fourier}. The operation up to any cut
is independent of the order of its cells. Suppose consecutive rows of
the cut all have the same processed width. A permutation $\pi$ of these
rows acts by relabeling their pending endpoints and by the Young action
on the active subword of the permutation
\begin{equation}\label{eq:ranks}
          \operatorname{rank}_{\pi U}\,\pi\,\operatorname{rank}_U^{-1},
\end{equation}
where $U$ is the ordered set of active positions and ranks start at one.
The same rule holds for columns of equal processed height.
\end{lemma}

\begin{proof}
First sweep whole columns. At the start of a column, the new image is
a marked position in the ordered list of images seen so far, including
the new one. Rows matched to later columns pass through. On the other
rows this is ordinary one-letter Fourier induction
\cite[\S\S3.3 and 4.2]{bgo}. For clarity, the coefficient for inserting the new
letter at image $i$ into a path of shape $\lambda\vdash m-1$, to reach
$\mu\vdash m$, is
\[
 \sqrt{\frac{d_\mu}{m\,d_\lambda}}\,
 \bra{P'}\rho_\mu((i\,\,i+1\,\cdots\,m))\ket{P,\mu/\lambda}.
\]
The other tableau just acquires its last box. This follows by applying
$\F_m$ to the coset representative times the inverse Fourier sum in
$S_{m-1}$ and using orthogonality there.

Here is a direct check of the factorization into cells. At the last
row a mark contributes $\alpha_\lambda(q)$ by \eqref{eq:hook}.
Otherwise write $p$ for the last old letter and $q$ for the last
output. Factor the cycle as the shorter cycle fixing $m$, followed on
the right by $(m-1,m)$, and restrict at the penultimate output shape.
When the two neighbors coincide the diagonal coefficient $1/(q-p)$
is multiplied by the ratio of induction normalizations,
$\alpha_\lambda(q)\beta_\lambda(p)$. On a detour the off-diagonal
coefficient $\sqrt{1-(q'-p)^{-2}}$, with $q'$ the other added box,
cancels the reciprocal factor in that ratio by \eqref{eq:update}.
This proves the rule by induction from the first row. In particular
there is no phase on the detour.

Every local operation has an inverse on the indicated path basis.
Two available cells have disjoint steps. A shared vertex is unchanged,
and a pending edge joining their positions makes the corresponding
steps inactive. Thus the cells commute, and exchanging consecutive
incomparable cells proves order independence.

At a cut after $z$ complete columns, fix the images in the remaining
columns. On the complement the partial map is just $\F_z$ in increasing
ranks. Left multiplication on these ranks gives \eqref{eq:ranks}.
For a band of width $z$ at a general cut, pass from the straight cut
to the given one via their intersection. All changed cells are outside
the band. A column with a still pending match into the band passes
through them regardless of the name of its partner. For a match
already processed, only the unchanged end shapes of the band matter.
This transports the action to the required cut.
Reflecting the grid exchanges the two tableaux, since the rule is
symmetric and the matrices are real. This proves the column assertion.
\end{proof}

\subsection{Runs of one sign}

Write $\cH$ for the trivial character ($\sigma=+1$) and $\cV$ for the
alternating character ($\sigma=-1$). A run is a consecutive set of
letters in one of these character spaces. A horizontal strip has at most
one box per column, and a vertical strip at most one per row.

\begin{lemma}\label{lem:strip}
On a skew interval of $k$ boxes the character space is one-dimensional
for a strip of the indicated type and zero otherwise. With contents
$c_1,\ldots,c_k$ in a legal order its unit vector has coefficients
\begin{equation}\label{eq:strip}
 v_\sigma(c_1,\ldots,c_k)
 =\sigma^{\inv(c)}\sqrt{\frac1{k!}
      \prod_{a<b}\left(1+\frac{\sigma}{c_b-c_a}\right)} .
\end{equation}
Inversions refer to increasing content. We also write $v_\sigma(B)$
for this vector on the strip $B$.
\end{lemma}
\begin{proof}
Adjacent incomparable swaps connect the legal orders, and the ratios
in \eqref{eq:strip} are the eigenvector ratios of the two-by-two
Young matrices. A forbidden adjacency in a row or column can be made
consecutive in a linear extension and forces the coefficient there to
vanish. Connectivity then forces every coefficient to vanish.
In the allowed case contents are distinct. Every illegal order reverses
a consecutive pair in a chain, giving a zero factor. To normalize, sum
the product over all orders and multiply by the Vandermonde.
The result is the antisymmetrization of
$\prod_{a<b}(c_b-c_a+\sigma)$. Its degree and leading part give
$k!$ times the Vandermonde.
\end{proof}

Consider a region between two cuts whose incident row and column runs
have opposite signs at each crossing. The cuts do not split runs.
Fix the still pending matches outside the region. Their endpoints are
holes, and the character on permutations of the remaining positions
is unchanged. On each pair of incident runs there is at most one
match by the transposition argument in the introduction. For a fixed
table of bits the stabilizer on the old positions imposes
Lemma~\ref{lem:strip}. On each run the remaining state is the normalized
signed shuffle of those old positions with the distinct pending partners.
Use the reference order with old positions first, then partners in
order of consumption. The choices at the two ends are independent,
since no pair has more than one match.

This convention is compatible with processing just one cell. If a run
has $m=a+s+f$ available positions with $a$ old, $s\in\{0,1\}$ in the
current cell and $f$ in future cells, the placement count factors as
\[
 \frac{m!}{a!}=\frac{m!}{(a+s)!}\binom{a+s}{s}.
\]
The corresponding permutations compose, so their signs multiply.
The future placements and $a+s$ are unchanged controls. In particular
the current mark is last in the reference order. This proves by
induction that it suffices to compress once at entry to a region and
expand once at exit. The original outside matches are retained, but
no extra copy of an internal bit survives its cell.

\subsection{The open cell}

Write $h,k$ for the active row and column lengths including a possible
match $s$. Let $a=h-s$, $c=k-s$, $r=|\kappa|$ and $m=r+a+c+s$.
Then $|R|=r+a$, $|S|=r+c$, and $|T|=m$. Write $\tau,\sigma$ for
the row and column signs. The case we need is $\tau=-1$, $\sigma=+1$
or its reflection. Let $w_{a,c}$ exchange consecutive groups of $a,c$
letters after the first $r$, preserving internal order and fixing the
last $s$ letters. In matrix elements a comma denotes concatenation of
successive skew vectors, with a common earlier tableau suppressed.

\begin{lemma}\label{lem:open}
The normalized coefficient of \eqref{eq:valley} on the two character
spaces is
\begin{align}
 U_{T,(\kappa,s)}
  &=\left(\frac{d_Td_\kappa}{d_Rd_S}
       \frac{h!k!\,|R|!\,|S|!}{m!\,s!\,a!\,c!\,r!}\right)^{1/2}
       \label{eq:overlap}\\[-2pt]
  &\quad{}\cdot
  \big\langle v_\sigma(S/\kappa),v_\tau(T/S)\big|
   \rho_T(w_{a,c})
  \big|v_\tau(R/\kappa),v_\sigma(T/R)\big\rangle .\notag
\end{align}
This matrix is orthogonal. Interchanging the axes gives the same
coefficient, with their labels exchanged.
\end{lemma}
\begin{proof}
The preceding placement argument and Lemma~\ref{lem:cut} identify
orthonormal bases of the same character subspace on the two sides of
the rectangle. To compute their overlap complete the rectangle to
the last $h$ rows and $k$ columns of a permutation of $m$ letters.
The outside paths to $S$ and $R$ can be chosen arbitrarily. Use the
permutation taking the ordered groups $[r,a,c,s]$ to $[r,c,a,s]$.
Apply the two character projectors and normalize by $\sqrt{h!k!/s!}$,
the square root of the orbit size.

Test the outside paths on a common tableau of shape $\kappa$ followed
by $v_\sigma(S/\kappa)$ and $v_\tau(R/\kappa)$ respectively. Before
projection the partial transform of the representative consists of
$\F_r$ on the identity and ordered additions of $a$ and $c$ letters
on the two sides. Each addition has identity representative, so its
new letters agree with the corresponding outside path. The tests
select that valley with coefficient
\[
 \sqrt{\frac{d_\kappa}{r!}}\,
 \sqrt{\frac{d_R r!}{d_\kappa |R|!}}\,
 \sqrt{\frac{d_S r!}{d_\kappa |S|!}} .
\]
The canonical mark is last on both sides. Projecting and normalizing
therefore multiplies this by
$\sqrt{h!k!/(s!\binom hs\binom ks)}=\sqrt{a!c!}$.
In the completed transform the same tests and the prescribed outgoing
vectors give the displayed matrix element times
$\sqrt{d_T h!k!/(m!s!)}$. Division proves \eqref{eq:overlap}.
Reflection inverts $w_{a,c}$ and exchanges bra and ket, which does
not change the real scalar.
\end{proof}
\section{A determinant for a cell}\label{sec:minors}

By reflection put $\cV$ on the rows and $\cH$ on the columns.
The four strips in \eqref{eq:valley} are then
\[
 R/\kappa,\ T/S\quad\text{vertical},\qquad
 S/\kappa,\ T/R\quad\text{horizontal}.
\]
Choose $l\ge\max(\ell(R),\ell(S))$ and pad with zeros. Set
\begin{equation}\label{eq:nodes}
 x_i=S_i+1-i\quad(1\le i\le l+1),\qquad
 y_i=R_i-i\quad(1\le i\le l).
\end{equation}
The inequalities $x_i\ge y_i\ge x_{i+1}$ are necessary. Indeed, write
$\kappa_i=R_i-e_i$ and $T_i=S_i+f_i$, where $e_i,f_i\in\{0,1\}$.
The remaining requirements are
$S_i\ge\kappa_i\ge S_{i+1}$ and $T_i\ge R_i\ge T_{i+1}$, besides the
sizes. They give the following complete list of constraints.
\begin{itemize}
\item If $x_i=y_i$, then $e_i=f_i=1$. Call these common contents $F$.
\item If $y_i=x_{i+1}$, then $e_i=f_{i+1}=0$. Delete this blocked pair.
\item All other choices are free subject to size.
\end{itemize}
Here the input subset $P$ consists of the selected $y_i$ and, if
$s=1$, the symbol $*$. The output subset $Q$ consists of the selected
$x_i$. Both have size $h$. This use of $P,Q$ as local subsets is
confined to the two minor formulas.

Remove both kinds of equalities to obtain strict lists $X,Y$ with
$|X|=|Y|+1$. Let $U_0$ be $A(X,Y)$ from \eqref{eq:cauchy} with a
unit wire reinserted at each common content in $F$. In particular
the finite labels on each side are still in increasing order.

\begin{theorem}[Mixed cell]\label{thm:minor}
In the normalized bases above,
\begin{equation}\label{eq:minor}
 U_{T,(\kappa,s)}=\det U_0[Q,P].
\end{equation}
Equivalently, put $[B<C]=|\{(b,c)\in B\times C:b<c\}|$, with $*$
larger than all finite contents. Up to the input and output signs
$(-1)^{[P\setminus F<F]}$ and $(-1)^{[Q\setminus F<F]}$, the map is
$\bigwedge^{h-|F|} A(X,Y)$. Also $|X|\le 1+$ the number of distinct
positive row lengths of $S$.
\end{theorem}

A free $y_i$ requires $S_i\ge R_i>S_{i+1}$, proving the size assertion.
The signs move the selected unit wires to the front of their respective
lists. To see what the determinant assertion says, take $R=S=(2,1)$
and $h=k=2$. Then $X=(-2,0,2)$ and $Y=(-1,1)$. In our column order,
\[
 A=\begin{pmatrix}
 -3/4&-1/4&\sqrt{6}/4\\
 \sqrt{6}/4&-\sqrt{6}/4&1/2\\
 1/4&3/4&\sqrt{6}/4
 \end{pmatrix}.
\]
The column of the cell indexed by $\{-1,1\}$ has no match. The two
columns indexed by $\{-1,*\}$ and $\{1,*\}$ each have one. They
belong to the same three-dimensional matrix $\bigwedge^2 A$, so the
match bit must be available for interference.

\subsection{One row against a horizontal strip}

First leave the rows ungrouped. Denote the two neighbors by
$\lambda,\nu$ in place of $R,S$, and let $q$ be the content of the
new box appended to $\nu$. A marked row has input $*$, and an old row
has input the last box $p$ of $\lambda$. The total number of inserted
letters through this row is $k=|\nu|+1-|\lambda|$. For $k=0$ the
column step is empty and the row passes through.

\begin{lemma}\label{lem:one}
If $\lambda\subseteq\nu$, use $B=\nu/\lambda$ and the rational function
\[
 f_{\lambda,B}(z)=f_\lambda(z)\prod_{d\in B}\frac{z-d}{z-d-1}
                 =f_\nu(z)\prod_{d\in B}\left(1+\frac1{z-d}\right).
\]
The row transform is the matrix \eqref{eq:cauchy} for this function
after cancellation, with a star column. If $\lambda\not\subseteq\nu$,
the missing box passes straight through with coefficient $+1$.
\end{lemma}
\begin{proof}
The second equality follows from \eqref{eq:update}. Telescoping along
each row gives \eqref{eq:nodes} with $\lambda,\nu$ in place of $R,S$.
Here $x_i>y_i\ge x_{i+1}$. A surviving $y_i$ means
$\lambda_i>\nu_{i+1}$ and a surviving $x_i$ means $i=1$ or
$\nu_i<\lambda_{i-1}$. These are exactly the allowed removals and
additions. The new squared weights are
\begin{align*}
 (\alpha'_q)^2&=\alpha_\nu(q)^2\prod_{d\in B}(1+1/(q-d)),\\
 (\beta'_p)^2&=\beta_\lambda(p)^2\prod_{d\in B}(1-1/(p-d)).
\end{align*}
For a mark, \eqref{eq:overlap} gives $\sqrt k\,\alpha_\nu(q)$
times the last-box coefficient of \eqref{eq:strip}. This is $\alpha'_q$.

For an old letter put $m=|\lambda|$, $N=m+k$, and
$v=s_{N-1}\cdots s_m$ with $s_i=(i,i+1)$. The prefactor of
\eqref{eq:overlap} is $\alpha_\nu(q)\beta_\lambda(p)$. Its remaining
matrix element is
\[
 H=\bra{v_+(B+p),q}\rho(v)\ket{p,v_+(B+q)}.
\]
The notation $B+p$ here means adjoining the indicated box.
With $J_i=\sum_{j<i}(j,i)$, the group algebra identity
\[
                  J_Nv-vJ_m=\sum_{j=m}^{N-1}(j,N)v
\]
gives $(q-p)H$ upon taking this matrix element. All $k$ summands have
equal matrix elements, since both vectors after transport are symmetric
on positions $m,\ldots,N-1$. For $j=m$ the permutation $(m,N)v$
fixes $m$ and acts in the symmetric tail of the ket. The resulting
overlap is the product of the first-$p$ and last-$q$ coefficients
through the common unit vector on $B$. By \eqref{eq:strip} these are
$\beta'_p/(\sqrt k\,\beta_\lambda(p))$ and
$\alpha'_q/(\sqrt k\,\alpha_\nu(q))$. This proves the ordinary entry.

In the remaining case $p$ must also be the emitted box. It is
incomparable with all boxes of $\nu/\kappa$. To move it through them
one must take the off-diagonal term at every swap. The product is
$\prod_{d\in\nu/\kappa}\sqrt{1-(p-d)^{-2}}$ independently of their
order. Its reciprocal is $\alpha_\nu(p)\beta_\lambda(p)$ by
\eqref{eq:update} and $\beta_{\kappa+p}(p)=1/\alpha_\kappa(p)$.
\end{proof}

\subsection{Summing over orders}

\begin{proof}[Proof of Theorem~\ref{thm:minor}]
First fix a legal order $q=(q_1,\ldots,q_h)$ of the output boxes.
Since it is vertical, $q_b-q_a\ne 1$ for $a<b$. Put
\[
 L_q=\prod_{a<b}(1-1/(q_b-q_a))^{-1/2}.
\]
Expand the row run in the incoming basis and apply
Lemma~\ref{lem:one} to successive individual rows. This is allowed by
order independence, or by splitting the rectangle into one-row
rectangles with the same column character. In the incoming order $p$,
a star in position $t$ contributes $(-1)^{h-t}/\sqrt h$ times the
coefficient of the unmarked order. Hence the permutation sign is
relative to star last.

For the moment interpret all coordinates as strictly interlacing reals
and omit blocked pairs. Consider the formal summand
\begin{equation}\label{eq:W}
 \frac{\sgn(p)}{\sqrt{h!}}L_q
 \prod_{j=1}^h A_{q_jp_j}
 \prod_{\substack{a<b\\p_b\ne *}}\left(1+\frac1{q_a-p_b}\right).
\end{equation}
The sum over all orders $p$ is a determinant. After the weights
are factored out its row functions on finite columns are
\[
 G_j(y)=\frac1{q_j-y}\prod_{a<j}\left(1+\frac1{q_a-y}\right).
\]
By partial fractions this is a triangular change from the rows
$1/(q_a-y)$, $a\le j$, with diagonal entry
$\prod_{a<j}(1-1/(q_j-q_a))$. Multiplying by $-y$ and sending
$y$ to $-\infty$ gives the same change on the column of ones.
The product of the diagonal entries is $L_q^{-2}$. The sum of
\eqref{eq:W} is consequently $\det A[q,P]/(\sqrt{h!}\,L_q)$ with
rows in the presented order.

We check that this formal computation specializes to the physical
sum. This matters, since some orders in the determinant need not be
tableau paths. Multiply all finite coordinates by $1+\delta$, and
increase each forced row coordinate by a further $\delta^2$, for
$\delta>0$ small. Upon taking $\delta\downarrow0$ a forced pair
$x,y$ contributes a unit wire. Indeed its squared weights are
asymptotic to $(x-y)c$ and $(x-y)/c$ with $c>0$, by cancellation
of the remaining factors. The off-pair entries go to zero. The
following two tests apply to the terms of \eqref{eq:W}.
\begin{enumerate}
 \item Each forced output must occur no later than its matching input.
 The two weights together are $O(\delta^2)$ and the only possible
 compensating pole is at a simultaneous entry or an earlier-output,
 later-input factor.
 \item If $y=x+1$ before perturbation, output $x$ cannot occur strictly
 before input $y$. The corresponding mixed factor tends to zero.
\end{enumerate}
A violation makes the term vanish, since each forced pair has at
most one compensating pole and the other denominators are bounded
away from zero. These tests also hold for every physical path.
A forced box still absent on arrival has to pass through immediately.
For the second test a unit gap of selected labels is a neighboring
gap $y_i-x_{i+1}=1$. While that old letter is pending, the upper row
has length $R_i-1=S_{i+1}$ and cannot support emission of the lower
box in a horizontal strip. A detour there would reverse two equal
old rows. An illegal old order reverses consecutive boxes of a
column, with $y_i-y_{i+1}=1$. The intervening $x_{i+1}$ must equal
$y_{i+1}$, as equality to $y_i$ would block it. The lower box is
therefore forced and a reversal violates one of the two tests.

For a remaining order, the lists at step $j$ have the earlier $q_a$
increased by one and the future finite $p_b$ decreased by one, with
the current pair unchanged. This follows from the two prefix shapes
in Lemma~\ref{lem:one}. The same-row inequalities can only improve.
A neighboring inequality can fail only if both sides of a unit gap
have moved, excluded by the second test. An original neighboring
equality is blocked. A new one involves either two moved labels or
one label moved across a unit gap. In the latter case selecting the
other label now would violate the second test. Thus neither label is
currently selected. An unremoved same-row equality is precisely a
simultaneous forced pair, giving the detour.
Thus after perturbation the step matrices converge to the required
entries, with unused equalities cancelled.

For completeness, in the squared row residue at $q_j$ each future
finite $p_b$ contributes $1+1/(q_j-p_b)$ relative to the unshifted
weight. Each earlier $q_a$ contributes $(1-1/(q_j-q_a))^{-1}$.
In the squared column weight at a finite $p_j$, the corresponding
factors are $1+1/(q_a-p_j)$ and $(1-1/(p_b-p_j))^{-1}$.
All of this follows by substitution in \eqref{eq:cauchy}.
The column-only factors cancel against \eqref{eq:strip} for the
old letters. The row-only factors give $L_q$, and the two square
roots of each positive mixed factor give exactly the product in
\eqref{eq:W}. One can do this cancellation before taking the limit,
using the perturbed product in \eqref{eq:strip} only on legal orders.
This proves the identification of summands.

Finally the sign from reordering $q$ into increasing order turns
$1/(\sqrt{h!}\,L_q)$ into $v_-(q)$. Factoring out this normalized
output vector gives \eqref{eq:minor}. Empty steps use the unique
unchanged path and the empty minor is one.
\end{proof}

\begin{example}\label{ex:forced}
Take $R=(2,1,1,1)$, $S=(2,1,1)$ and $h=3$. The content $-1$ is blocked
and $-3$ is forced. The free lists are $X=(-4,0,2)$ and $Y=(-2,1)$.
For $P=\{-3,-2,1\}$ and $Q=\{-4,-3,0\}$ the free minor is
$1/\sqrt3$, but the cell entry is $-1/\sqrt3$. Moving the forced
wire to the front costs one swap on the output side.
\end{example}

\section{Exchanging two strips}\label{sec:ribbon}

We also need to apply a block permutation inside a tableau. This time
$\kappa,T$ in \eqref{eq:valley} stay fixed and the middle shape changes
from $R$ to $S$. Exchange a vertical run of $h$ letters followed by a
horizontal run of $k$ letters, preserving internal orders. The matrix
element is the overlap in \eqref{eq:overlap} with $s=0$, without its
positive prefactor.

There is no $2\times2$ square in $T/\kappa$. In such a square the
right box in each row would have to be horizontal, contradicting the
column condition. Hence the components are ribbons with consecutive
contents $[L_i,U_i]$, read from southwest to northeast by right and
up steps. Indeed repeated content in a skew diagram forces a square.
Consecutive contents must be neighbors, so distinct intervals are
separated by at least one missing integer. Order the intervals increasingly.

Let $P_0$ be the targets of up steps and $Q_0$ their sources, identified
with their contents. In the vertical-first order each up target must
be vertical and each right target horizontal. In the other order
the same conditions hold on sources. These local conditions also
suffice, by checking neighboring boxes along rows and columns.
Thus the two vertical sets are
\[
  P=P_0\cup L_J,\qquad Q=Q_0\cup U_I,\qquad
  |I|=|J|=v=h-|P_0|,
\]
where a subscript selects the indicated component endpoints.

\begin{proposition}\label{prop:ribbon}
Let $B$ be the square matrix \eqref{eq:cauchy} on $x'_i=U_i+1$,
$y'_i=L_i$. The stable exchange has entry
\begin{equation}\label{eq:ribbon}
 (-1)^{\binom h2-\binom v2+[Q_0<P_0]+[Q_0<L_J]+[U_I<P_0]}
          \det B[I,J].
\end{equation}
The reverse exchange is its transpose.
\end{proposition}
\begin{proof}
Use the lists of \eqref{eq:nodes} before deleting equalities, now
denoted $X_0,Y_0$. By the Cauchy determinant formula and
\eqref{eq:cauchy}, the square of the finite-column minor in
Theorem~\ref{thm:minor} is
\[
 \frac{\prod_{q\in Q,\,y\in Y_0\setminus P}|q-y|\,
       \prod_{p\in P,\,x\in X_0\setminus Q}|p-x|}
      {\prod_{q\in Q,\,x\in X_0\setminus Q}|q-x|\,
       \prod_{p\in P,\,y\in Y_0\setminus P}|p-y|}.
\]
Tied labels are either both selected or both unselected, so the
same formula holds by continuity. In an unselected output row the
node is $T_i+1-i$, and in an unselected input row it is
$\kappa_i-i$. Consequently $X_0\setminus Q$ is a fixed list plus
$U_i+1$ for $i\notin I$, and $Y_0\setminus P$ a fixed list plus
$L_j-1$ for $j\notin J$. Complete each numerator product over
optional endpoints to all endpoints and divide by the selected ones.
The only joint dependence on $I,J$ is
$\prod_{i\in I,j\in J}|U_i+1-L_j|^{-2}$. All completed optional
factors are nonzero by separation. The prefactor in
\eqref{eq:overlap} also separates for fixed lengths. The same joint
product occurs in $|\det B[I,J]|^2$. Hence the absolute values differ
only by positive row and column scalings.

The sign of a Cauchy minor on increasing lists is
$(-1)^{\binom h2+[Q<P]}$, with selected ties approached from above.
The comparisons $U_i<L_j$ agree with $U_i+1<L_j$. Removing the
minor sign of $B$ leaves exactly the exponent in \eqref{eq:ribbon},
a sum of an input and an output phase. Both matrices are orthogonal,
since the stable permutation conjugates the run subgroups.
If $O=D_1 U D_2$ with $O,U$ orthogonal and $D_i$ positive diagonal,
then $D_1^2U=UD_2^{-2}$. Every nonzero entry has scaling one.
\end{proof}
\section{The exterior-power circuit}\label{sec:compile}

The determinant formula is only useful if all the factors in the tensor
power can be applied cheaply. In particular, constructing the weights
separately for each occupied register would cost too much.

\begin{proposition}\label{prop:exterior}
Let $K\ge1$ be a public bound on the order of $A$ in
\eqref{eq:cauchy}, in either geometry. The actual order, sorted lists
of integer coordinates, and exterior degree $v$ can be quantum inputs.
The coordinates fit in $d$ bits after a common translation. On sorted
$v$-subsets there is a circuit for
\[
       \ket{P,0}\longmapsto
             \sum_{|Q|=v}\det A[Q,P]\ket{Q,0}.
\]
At clean operator error $\eta$ it costs $O(KL^7)$ gates and
$O(KL^6)$ qubits, for
$L=2+d+\cl{\log_2(2K)}+\cl{\log_2(1/\eta)}$, $0<\eta\le1/2$.
It preserves the lists, size, and degree.
\end{proposition}

\subsection{Reversible preliminaries}\label{sec:primitives}

We detail the conventions for the count. Comparisons and additions
on $w$ bits cost $O(w)$ gates. Products and divisions with remainder
cost $O(w^2)$ by the schoolbook algorithms. A Boolean calculation can
be run reversibly by keeping the modified bits, copying its answer,
and reversing~\cite{bennett}. A zero divisor or an invalid address is assigned a
fixed default. Every physical circuit is unitary on all bit strings.

A sorting network on $s$ records of $O(L)$ bits uses $O(sL^3)$
gates when $\log(2s)=O(L)$ \cite{batcher}. Carry a position field
to make ties stable. To answer many read requests, sort the source
and request records by key, with each source before its requests,
propagate the source value within each segment, and undo the sort
after copying the answers. For $s$ sources and requests in total,
this costs $O(sL^3)$ even for repeated addresses. A list of intervals
can likewise be expanded to a prescribed capacity by placing starting
records at their prefix ranks. Moving quantum payloads uses controlled
swaps. Only unchanged data may be used to recompute the switches.
If a classical encoding is to be replaced, we compute the new one and
erase the old one using the inverse encoding.

We use the following precision facts. A real two-way rotation with
nonnegative amplitudes proportional to $\sqrt a,\sqrt b$ for
$O(L)$-bit nonnegative integers can be made to error $2^{-p}$,
$p=O(L)$, in $O(L^5)$ gates. Zero branches are exact. For example,
compute $\sqrt{\min(a,b)/\max(a,b)}$ by binary square root after
division, and use $\arctan$ on $[0,1]$. Above $1/2$ use
$\arctan x=\pi/4+\arctan((x-1)/(x+1))$. Now $O(p+1)$ terms of
the power series suffice. On a dyadic argument the truncated sum
can be evaluated over a common denominator with $O(L^2)$ bits
using $O(L)$ products and divisions. A constant number of guard
bits in the argument suffices by the derivative bound, and twice
the desired precision before square root suffices. Angle constants
can be generated by the same series and the addition formula.
Synthesize the $O(L)$ controlled binary rotations to error
$2^{-p}/O(L)$ apiece by Solovay--Kitaev \cite[Theorem~1]{sk}, using $O(L^4)$
gates apiece. To remove a projective phase, use a synthesized
half-rotation $V$, controlled $X$, the actual inverse $V^\dagger$,
and controlled $X$, in time order. The active operation is
$XV^\dagger XV$ and the inactive one is exactly the identity.
The same method applies to a signed Young generator after separating
the order bit of its two boxes, using a reflection and the sign of
the content difference. At a forced pair use the exact sign.

\paragraph{Uniform permutations.}
On $a$ positions, use independent digits $r_i\in\{0,\ldots,i-1\}$
for $1\le i\le a$, where $r_i$ counts earlier smaller values.
Prepare a digit by bisection, taking the sizes of the two remaining
integer intervals for $a,b$ in the rotation rule. At public capacity
$s$, fixed points after $a$ use $r_i=i-1$. This costs $O(sL^6)$
gates. The sign is $(-1)^{\sum_i(i-1-r_i)}$.

Here are details of the conversion, since a scan per digit would be
quadratic. Decode in decreasing order of $i$, assigning rank $r_i$
among the unassigned values, starting at rank zero. Split the value
range in half. A scan with the remaining left count routes each
digit left, decrementing the count, or right, subtracting the count
from its rank. Stably group by side and recurse on the two fixed
lengths. Return the leaf values to position order. In reverse, split
the positions in half and sort by value to count, for each right
position, smaller values on its left. Each pair contributes at just
one split. These conversions cost $O(sL^4)$ each, including erasure
of their histories. They also work for a collection of variable
lengths with fixed total capacity. For example, a global digit in a
block is the local digit plus the block offset, so the same conversion
decodes block-preserving permutations.

A uniform shuffle of old positions with distinct pending labels can
now be made or erased at the same cost per total capacity. Order the
old positions increasingly to compute its character, then append an
independent uniform permutation of them. Placing these permuted labels
in their slots gives a uniform permutation of all slots, by unique
factorization. Cancel the shuffle sign before erasure. The auxiliary
permutation of old positions is unsigned.

\subsection{Computing the weights once}\label{sec:masses}

Interlacing controls the precision needed for the residues. On each
side of a fixed node, the increasing distances in numerator and
denominator alternate. Pairing consecutive factors bounds their ratio
between $2^{-d}$ and $2^d$, by telescoping. Thus every positive
squared weight lies in $[2^{-2d},2^{2d}]$. In particular, small
denominators in the raw product formulas do not require exponentially
many fractional bits.

We use the logarithmic multipole expansion of Greengard and
Rokhlin~\cite[Theorem~2.1]{fmm} on the real line. Give an $x$ charge
$-1$ and a $y$ charge $+1$. For each node $a$ compute
\[
              \sum_{s\ne a} e_s\log|a-s|,
\]
negating for a $y$ target. This gives the log of its squared weight.
For a pair at distance at least two use the coarsest dyadic width $w$
at which their boxes are non-neighbors. Their parents are neighbors,
so the target box index minus the source box index is
$j\in\{-3,-2,2,3\}$. The parent test selects each such pair exactly
once. Distance one contributes zero.

For a fixed width and offset put
\[
 u_s=2(s\bmod w)+1-w,\qquad c=2jw+2(a\bmod w)+1-w,\qquad
 M_i=\sum_{s\text{ in source box}} e_s u_s^i .
\]
Since $a-s=(c-u_s)/2$ and $|u_s/c|\le1/3$, the box contribution is
\begin{equation}\label{eq:moments}
 M_0\log(|c|/2)-\sum_{i=1}^p\frac{M_i}{i c^i}
                  +O(K2^{-p}).
\end{equation}
All targets requesting a box use the same integer moments. A segmented
sum and a sorted join make them available to every such target.

For clarity, the following choices suffice for the bit costs. Take
$p$ a sufficiently large constant times $L$. The rational sum in
\eqref{eq:moments} has common denominator $p!\,|c|^p$. To compute the
logarithm, scale $|c|$ to $z\in[1,2)$ and use $p$ terms of
$2\sum_{i\ge0} u^{2i+1}/(2i+1)$, $u=(z-1)/(z+1)$, also using
$u=1/3$ for $\log 2$. The tails are bounded by $2^{-p}$. With
$u=A/B$ the denominator $(2p)!\,B^{2p}$ suffices. The integer
moments, common denominators and partial sums use $O(L^2)$ bits.
Round once per box to $p$ fractional bits and add exactly. Summing
over widths gives log error $O(dK(d+1)2^{-p})$. For a resulting
logarithm $z$ with $|z|\le p$, use the first $16p$ terms for
$\exp z$, with common denominator $(16p)!\,2^{16p^2}$.
The tail is at most $e^p(e/16)^{16p}$. The weight bounds above
show that taking $p$ sufficiently large gives relative error at most
$2^{-c_0 L}$ for any fixed $c_0$, also after rounding the result
to $O(L)$ bits. Empty boxes are flagged exactly.

There are $O(d)$ width and offset choices, $O(p)$ moments at each,
and $O(K)$ records. Powers and denominators are generated successively.
Each arithmetic operation on $O(L^2)$ bits takes $O(L^4)$ gates.
A sort of $O(K)$ such words costs $O(KL^4)$ gates. Thus the whole
table, including its reversal, costs $O(KL^6)$ gates and at most
that many temporary qubits. Only the final $O(L)$-bit masses and
their dyadic box sums are retained during the walks.

\subsection{The one-particle map}\label{sec:walk}

Reserve four signed offsets at each of $d$ dyadic widths, two
descriptors for distance-one singletons, and one for the star.
Let $J$ be the least power of two at least $4d+3$. Unused descriptors,
including the star when absent, give misses. Thus the descriptor
capacity and the number of amplification steps are public.
For a dyadic descriptor use the same signed difference of box
indices (the $x$ index minus the $y$ index) in both launches.
Both check that the parent boxes are neighbors, as in
Section~\ref{sec:masses}. An offset alone could select the same pair
at two widths. Each box has at most one partner per descriptor.
For a matched rectangle $B\times C$ write
\[
 a^2=\sum_{x\in B}\alpha_x^2,\qquad b^2=\sum_{y\in C}\beta_y^2,\qquad
 t=4J,\quad \theta=\frac{\pi}{4t+2},\quad z=J\sin\theta .
\]
In the star rectangle $B=X$, take $b=1$ and use gap one.
The following construction uses oblivious amplification in the sense
of~\cite[Lemma~3.6]{oaa}. We give the normalization and reflection signs explicitly.

Define two isometries $L_0,R_0$ into common registers for the two
labels, descriptor and flags. Both start in a uniform superposition
of descriptors. The left isometry keeps $x$ and prepares $y$ with
amplitude $\beta_y/b$. The right one keeps $y$ and prepares $x$ with
amplitude $\alpha_x/a$. On the right, give the zero flag amplitude
\[
             z\,ab/|x-y|
\]
and apply the sign of $x-y$, using a positive sign at the star.
Misses use disjoint failure flags. A nonempty finite rectangle has
constant entry sign. Testing $A[B,C]$ against the two normalized
weight vectors gives $ab/\max|x-y|\le1$. The largest gap divided by
the smallest is at most three. Hence the flag amplitude is at most
$3z<3\pi/16$, with room for rounding. A single matching descriptor
contributes to each pair, giving
\[
             L_0^\dagger R_0=(\sin\theta)A.
\]
The source spaces of $L_0,R_0$ consist only of valid labels.
Each launch preserves its source and uses only occupied partners
on a successful branch.

For unit input $q$ the vectors $u=L_0Aq$ and
$u'=(R_0q-\sin\theta\,u)/\cos\theta$ are orthonormal. In this plane
\[
        (2R_0R_0^\dagger-I)(I-2L_0L_0^\dagger)
\]
increases the angle from $u'$ towards $u$ by $2\theta$.
Start with $R_0 q$, repeat the product $t$ times and undo the left
launch. Since $(2t+1)\theta=\pi/2$, the clean output is $Aq$ with
positive phase.

\paragraph{Doing all particles together.}
Antisymmetrize the sorted input labels by preparing a uniform permutation,
phasing by parity, and routing the labels. Their ranks recover and erase
the permutation. This is the sorting construction for antisymmetric
states \cite[\S II]{berry}, with the variable-size permutation circuit above.
Apply the one-particle transform to each occupied slot. Reverse
antisymmetrization on the output. The matrix on increasing subsets is
$\det A[Q,P]$ by the alternating expansion. The vacuum is fixed.

\paragraph{Reflections with shared workspace.}
Fix the lists, the finite table and the degree. Each of the $K$
signal registers contains both labels, a descriptor and its own flags.
Let $H$ denote the shared temporary space. For either launch we
construct a finite circuit $\widehat U$ satisfying
\begin{equation}\label{eq:parallel-launch}
 \widehat U\bigl(\ket{\psi}\otimes\ket{0}_H\bigr)
   =\left(\bigotimes_{i=1}^K\widehat U_i\right)\ket{\psi}
       \otimes\ket{0}_H
\end{equation}
for every joint signal state, even with nonzero flags. Each
$\widehat U_i$ is unitary on the full local register and is the
identity in a disabled slot.

Indeed, a batched read of a table $T$ acts on each request as
$\ket{a,r}\mapsto\ket{a,r\mathbin{\mathrm{xor}}T(a)}$, with zero
for a missing key. Sort copies of the keys with their slot numbers,
route the answers back, add them by exclusive or, and reverse the
calculation. This works for arbitrary answer bits and repeated keys.
In the binary descent of the partner box~\cite{gr}, the two child
masses are queried using only the retained source, the descriptor
and the preceding prefix. The bit being rotated is absent from the
key. Compute the angle, rotate that bit, then reverse the arithmetic
and the reads before changing any key. The last rotation uses both
labels and the descriptor for the gap and box masses, leaving its
target flag out of the controls. Use fixed defaults on invalid strings
and empty prefixes. The sign and the remaining flag operations are
local. Thus each layer restores $H$ and acts separately on the slots
on every basis input, proving \eqref{eq:parallel-launch} by linearity.

The zero-$H$ subspace is finite dimensional, so the adjoint restricts
there to the product of the local adjoints as well. For each occupied
slot let $\Pi_i$ test that its source is valid and all its other
signal wires are zero. Membership is another batched read, erased
after applying the phase. Use $S_i=2\Pi_i-I$ on the right and
$S_i=I-2\Pi_i$ on the left, with $S_i=I$ in disabled slots. On
$H=0$ we obtain
\[
 \widehat U\bigl((\textstyle\bigotimes_i S_i)\otimes I_H\bigr)
       \widehat U^\dagger
 \big|_{H=0}
   =\bigotimes_i\bigl(\widehat U_i S_i\widehat U_i^\dagger\bigr).
\]
These are the individual range reflections, since the range in slot
$i$ is the image of $\Pi_i$ under $\widehat U_i$. Taking the direct
sum over the unchanged controls allows coherent tables and degrees.
Uncompute the table once after all the walks.

\begin{proof}[Proof of Proposition~\ref{prop:exterior}]
There are $O(L)$ launch layers per walk and $O(L)$ levels per launch.
Even if each join includes all $O(K(d+1))$ nonempty prefix records
of $O(L)$ bits, it costs $O(KL^4)$ gates by
Section~\ref{sec:primitives}. Each level uses at most one two-way
rotation per particle. The $O(L^5)$ gates per rotation include
computing the angle and synthesizing its $O(L)$ binary rotations.
The flag step, including its squared amplitude to $O(L)$ bits,
and the sign tests fit the same $O(KL^5)$ bound per level.
Only $O(KL^2)$ table bits are retained. Each level releases its
scratch, and the $O(KL^6)$ work qubits for table construction
can be reused. Including permutation preparation and reversal gives
$O(KL^7)$ gates and $O(KL^6)$ live qubits.

Here are more details on errors in this argument. Relative error
$\delta<1/4$ in both positive child masses changes the normalized
two-component vector by $O(\delta)$, by bounding each amplitude ratio.
The same holds for the acceptance amplitude up to absolute rounding
error, by the slack above. In general a clipped probability error
$\delta$ changes a two-way rotation by $O(\sqrt\delta)$ in norm.
Compute the public $z$ by a convergent sine series with $O(L)$ guard
bits as needed. The fixed-point errors are thus at most
$2^{-c_1L}$ per two-way rotation for any prescribed constant $c_1$
by increasing the constants in the precision. For a launch these
bounds hold in operator norm on its input space by direct sum over
the retained source and table. If each local launch isometry has
error at most $\xi$, its range projector has error at most $2\xi$.
By \eqref{eq:parallel-launch} the product of signed reflections
therefore has error at most $4v\xi$ on the whole signal space.
The first launch and final inverse cost at most $v\xi$ each, the
latter evaluated on the ideal image. Telescoping gives
$(8t+2)v\xi$ for the walks. Since $t=O(L)$ and each launch uses
$O(L)$ two-way rotations per particle, the precision above suffices for
total error $\eta$ including both changes of permutation basis.
Section~\ref{sec:cost} gives the common precision for the circuit.
\end{proof}

\subsection{Local storage and conversion}\label{sec:storage}

Store a shape by the maximal ranges of rows of constant positive
length, called plateaus. A shape of area at most $N$ has at most
$\sqrt{2N}$ plateaus. A horizontal strip can grow only the first row of
a plateau, including the first zero row. Store its nonempty row
intervals in absolute coordinates, and use column intervals for a
vertical strip. If $C$ bounds the number of corners plus one along
the path, a run of length $h$ needs at most $\min(h,C)$ records.
Transposing a compact shape exchanges breakpoints and cumulative heights.

\paragraph{Open cells.}
For \eqref{eq:valley} compute $h=|R|-|\kappa|+s$ and
$k=|S|-|\kappa|+s$. They will be erased from $|T|-|S|,|T|-|R|$.
Refine the breakpoints of $R_i,S_i,S_{i+1}$ together. Both types
of equality in \eqref{eq:nodes} are unions of intervals of consecutive
contents. Free labels are expanded individually by prefix ranks,
using Theorem~\ref{thm:minor}. The input subset and the neighbors
recover the old shape by decrementing $R$ on the selected rows,
and recover the bit by star membership. Use this inverse to clear the
old shape and bit \emph{before} applying the exterior power. Count
the two cofactor signs by strict prefix counts against the forced
intervals. The output subset increments $S$ to $T$ and can then
be cleared. Zero lengths just move a flat edge. No copy of a hit,
including its contribution to an old length, can survive the mixing.

Keep one moving vertex and the strip increments of the cut. Move the
vertex across an edge by adding or subtracting its intervals, splitting
and coalescing plateaus. The opposite operation erases the preceding
vertex. At a cell reconstruct the neighbors, erase the increments,
apply the cell, form the two new increments and clear the neighbors.
With Proposition~\ref{prop:exterior} this costs $O(CD^7)$ gates
per cell and $O(CD^6)$ temporary qubits when $L=O(D)$.

\paragraph{Ribbon exchanges.}
Sort the two strips by content. A gap separates components. Within
a component, coalesce consecutive steps in the same direction, even
across the old division into strips. Keep the starting box and the
lengths and directions of the resulting segments. This geometry and
the selected subset in Proposition~\ref{prop:ribbon} recover the
division. Erase the input lists, their occupied record counts and
the sorting history before applying the exterior power. Only the
capacities of the two lists are fixed in advance. All phases there are
counts between unions of integer intervals. Split at the two sets of
endpoints and use prefix counts, with $\binom l2$ strict pairs within
an overlap of length $l$. A component contains at least one straight
segment. Thus the gate and scratch bounds here use the sum of the
two record capacities in place of $C$, without loading an ambient
diagram.

\paragraph{Conversion between words and strips.}
For a remaining strip of $m$ boxes, the probability that the last
content is $q$ follows by dividing \eqref{eq:strip} by the shorter
coefficient. It is
\[
        \frac1m\prod_{p\ne q}(1+\sigma/(q-p)).
\]
In the coordinates $\sigma p$, the chains are separated integer
intervals $[a_i,b_i]$. A deletion uses their right endpoints.
Telescoping gives probability
\[
  \frac{b_i-a_i+1}{m}\prod_{j\ne i}\frac{b_i-a_j+1}{b_i-b_j}.
\]
This is the square-case residue at $b_i$ with zeros $a_j-1$, divided
by $m$. Build one table of masses as in Section~\ref{sec:masses}
and sum them up a binary tree on the interval records. Visit the
$O(C)$ nodes in a fixed order, controlling each rotation on the
prefix already chosen. Apply the phase $\sigma^{\#\{p:p>q\}}$ in
the original contents and write the chosen box to the output.
Reverse the table computation while the strip is intact. The
box identifies the chosen endpoint, so clear the choice and
shorten the strip. Inserting the box back recovers the preceding
list. The table costs $O(CD^6)$ gates, and each tree node costs
$O(D^5)$. Thus $O(CD^6)$ gates and as many temporary qubits
suffice for a clean deletion.

After removing the shuffle of Section~\ref{sec:primitives}, a run of
full length $h$ may have fewer than $h$ old boxes. Visit output slots
$j=h,h-1,\ldots,1$, deleting into slot $j$ exactly when the current
count is $j$. Erase this test from the occupancy bit of the output
slot. The new count alone would be ambiguous. This gives the
normalized word in the first slots, with the rest blank. The
unordered boxes recover the initial strip. Reuse the working list
and scratch at each step. The adjoint compresses the word on the
signed subspace.
\section{Batching both axes}\label{sec:bands}

Use $F(b)$ for a Fourier circuit with public capacity $b$. Its size
$a\le b$ can be an unchanged quantum input. A shorter permutation
fixes the remaining positions, and inactive output records are blank.
Use $P_N(b)$ for the controlled action of a permutation on $b$ successive
labels of a tableau of area at most $N-b$. The unused $b$ boxes in
this convention allow for temporary padding. The permutation is an
input and is returned unchanged. A physical word can consist of just
the $b$ box records. Adjacent Young matrices see only their two
arguments.

Fix a large integer $M$. For $b\ge M$ let $w=\fl{b/M}$ and cut
each axis into consecutive blocks of capacity $w$. Empty positions
are allowed in the last blocks. For each block save its shape and
tableau index by Lemma~\ref{lem:index}. In a shape $\nu$, band $j$
consists of the complete rows
\[
                          2^j\le i<2^{j+1}.
\]
Give these bands consecutive labels in increasing order of $j$.
Within each band we may fill either by rows ($\cH$, one run per row)
or by columns ($\cV$, one run per column). These choices give standard
tableaux. Indeed the other bands occupy complete preceding or following
rows. With them fixed the available fillings form one copy of the
straight representation of the band translated to the origin. The
translation shifts all contents equally. Consequently a band can
change from one filling to the other by a smaller index change.
The operation on a transported band is the conjugate by its stable
move, by \eqref{eq:extract}.

\begin{lemma}[Band counts]\label{lem:area}
For two blocks with shapes $X,Y$, the following prescription uses at
most $4|Y|+2|X|$ pairs of runs. For $j\le k$, pair the rows of
band $j$ of $X$ with the columns of band $k$ of $Y$. For $j>k$
interchange rows and columns.
\end{lemma}
\begin{proof}
Let $h_j,v_j$ be the height and width of a band, zero when empty.
Then $h_j\le2^j$ and $v_j=\nu_{2^j}$. For $j>0$ charge
$2^{j-1}v_j$ to the rows in $(2^{j-1},2^j]$. Together with row one
these intervals are disjoint, so $\sum_j2^jv_j\le2|\nu|$. Hence
\[
  \sum_{j\le k}h_j(X)v_k(Y)\le\sum_k 2^{k+1}v_k(Y)\le4|Y|.
\]
The strict inequality in the other triangle gives the factor two.
\end{proof}

\paragraph{A single cut.}
Stably group the image bands by decreasing $j$ and the domain bands
by increasing $k$. On the input these are relabelings of a permutation.
For example, with four band indices the pairs of orientations,
image first, are
\[
\begin{array}{c|cccc}
 j\backslash k &0&1&2&3\\ \hline
 3&\cV\cH&\cV\cH&\cV\cH&\cH\cV\\
 2&\cV\cH&\cV\cH&\cH\cV&\cH\cV\\
 1&\cV\cH&\cH\cV&\cH\cV&\cH\cV\\
 0&\cH\cV&\cH\cV&\cH\cV&\cH\cV
\end{array}
\]
Each entry represents all pairs of blocks with those two band indices.
The region $j>k$ is northwest closed. Use $\cV$ on image bands and
$\cH$ on domain bands throughout that region. At its boundary each
band has constant processed width or height. Expand to the ordinary
cut, switch all bands by Lemmas~\ref{lem:cut} and~\ref{lem:index},
and process $j\le k$ in the other orientation. Within each region
the compression of Section~\ref{sec:grid} keeps just the incident
table and the exterior matching. In particular a pair which will
only meet after the switch need not yet have opposite signs.

The two sorting permutations are undone on the output by \emph{two}
calls to $P_{2b}(b)$. The shape controls are still present. Once the
bands have returned to the original blocks, each block is in the
known final filling of its shape. Restore its saved tableau directly
from that filling. To see this, commute each index change through the
stable relabelings by \eqref{eq:extract}, and through the sweep by
Lemma~\ref{lem:cut}. Within the original shape they are just changes
of independent band fillings. This proves the ideal Fourier identity
on every initial vector, including superpositions of shapes.

\paragraph{Cost of an index change.}
One use of $E$ or $E^\dagger$ on an interval of capacity $v$ calls
at most one $F(v)$ and one $P_N(v)$. On the initial permutation a
relabeling suffices for the latter. At a cut use \eqref{eq:ranks}.
Gather active positions in increasing order, compute their induced
permutation from the matching and controlling permutation, act on the
active word, and scatter in the new rank order. Erase the old controls
before relabeling the pending endpoints, or recover them with the
inverse permutation. Two bands on different axes can share a pending
edge. Their actions commute, but the matching used in a call is always
the current one. Its old value is never retained through an index change.

For a shorter active word, append boxes to the first row of its outer
endpoint and extend the permutation by fixed points. These boxes are
preserved by the ideal action. For $v\le b/2$ the area bound is
$N-b+v\le N-v$. In the Fourier circuit take $N=2b$, with only the
two final undoings at width $b$. In each of these, pad an output
tableau of size $a\le b$ by $b-a$ first-row boxes, so the area is
exactly $b=2b-b$. An inactive action can use the one-row tableau
and the identity permutation.

For later use, endpoints of an isolated skew word can be completed
from the unordered set of its boxes. On each changed row take the
rightmost occupied column as the outer length and subtract the occupied
count for the inner length. Fill an unchanged gap on both sides with
the next changed row's outer length, or zero below the last one.
Indeed the inner length just above a gap was at least the common
length in the gap, which in turn was at least the next outer length.
Thus both diagrams are partitions, the area did not increase, and
all physical box coordinates are unchanged. Long gaps are encoded by
their endpoints. Such data can be erased from the same unordered set
after an action.

\paragraph{Widths of the calls.}
When several bands of the same block change index, sort them by
decreasing area, breaking ties by their original index. Use one pair
of extractions per rank $i$, with capacity $v_i=\fl{w/i}$.
Include empty bands through the public band count. If the sorted
sizes are $a_{(i)}$, then
\begin{equation}\label{eq:rankcost}
 a_{(i)}\le v_i,\qquad
 \sum_i v_i^{6/5}\le
 w^{6/5}\left(1+\int_1^\infty x^{-6/5}\,dx\right)=6w^{6/5}.
\end{equation}
Only the order of calls is changed. No permutation of the representation
is hidden in this sort. The intervals may be disjoint and far apart.
A batched lookup finds the selected interval from the saved shape and
the known band order. A full scan of the current word per rank is
affordable. Charging a width-$w$ recursive call for every band would
instead introduce a logarithm in the recursive coefficient.

\section{Permutations of a short interval}\label{sec:actions}

If the cost of $P_N(b)$ were proportional to $b\sqrt N$, even $M$
calls of width $b/M$ would use up the whole budget. The estimate we
will prove simultaneously with the Fourier bound is
\begin{equation}\label{eq:short}
     P_N(b)=O(N^{3/10}b^{6/5}D^7)
       =O\bigl(b\sqrt N\,(b/N)^{1/5}D^7\bigr)
\end{equation}
in gates. What matters is the exponent of $b$ at \emph{fixed} $N$.

\subsection{From arbitrary permutations to stable exchanges}

Use $G_N(b)$ for the permutation gathering the even positions before
the odd ones, in zero-based order and stably within each class. Use
$B_N(b)$ for the stable exchange of two adjacent lists with given
lengths summing to $b$. The operations here are actions on a Young
representation. A physical sort of the box records would implement a
different operation.

We use the recursive decomposition of a Bene\v{s}
network~\cite{benes}. Pair adjacent positions at both input and output of the specified
permutation $g$. Each input position is an edge joining its input pair
to its output pair. If $b$ is odd add a dummy edge fixing the last
position of the extended permutation. Define the two involutions on
edges by $s(i)=i\mathbin{\mathrm{xor}}1$ and
$t(i)=g^{-1}(g(i)\mathbin{\mathrm{xor}}1)$. Each component is an
alternating even cycle, allowing a double edge. The two orbits of
$st$ in it are its two color classes. Give the dummy the least rank.
Color the class of smaller minimum rank lower and the other upper.
Both neighbors of the dummy are then upper. The dummy is used only
to compute the controls.

All orbit minima are computable by doubling. Starting with
$p_i=st(i)$ and the rank $a_i$, replace
$(p_i,a_i)$ by $(p_{p_i},\min(a_i,a_{p_i}))$ in fresh arrays.
After $\cl{\log_2(b+1)}$ batched joins we have the minima. Switch
within pairs at the input, gather the upper edges, act recursively
on the two contiguous groups, undo the gather, and switch at the
output. The child permutations send $\fl{i/2}$ to $\fl{g(i)/2}$
within the selected color. Every switch and child control is erased
from $g$. The two widths are $\cl{b/2},\fl{b/2}$, and two gathers
are used. Computing and erasing the controls costs $O(bD^4)$ gates
by the doubling procedure. The $O(b)$ input and output switches
also apply controlled adjacent Young generators. Each costs $O(D^5)$
gates by Section~\ref{sec:primitives}, giving $O(bD^5)$ local gates
in all. The inverse has the same cost.

For a gather split at $a=2\fl{b/4}$. Recursive gathers give
$E_1,O_1,E_2,O_2$. Exchange $O_1,E_2$ by one $B_N(\cl{b/2})$.
Use adjacent generators for bounded widths. In particular the costs
of the two sorts of bisection have no recursive controls depending
on an intermediate tableau.

\subsection{A stable exchange when the number of corners is small}
\label{sec:ordinary}

Assume for now that all shapes on the interval have $O(C)$ corners
for every ordering between its endpoints. Subdivide both lists into
blocks of capacity $w=\fl{b/M}$ as before. A list may have shorter
actual length than its specified capacity, with empty final blocks.
Save each block index and fill its bands. In each list sort bands
by increasing key $j$, preserving the original order for equal keys.
Here are the stable moves needed to exchange the two lists.
\begin{enumerate}
\item Collect the left list by appending one block at a time to the
sorted part. Use $\cV$ on the sorted part and $\cH$ on the incoming
block. A merge crosses precisely the strict inversions. Turn the
new block to $\cV$ afterwards. Collect the right list from its far end,
prepending $\cV$ to accumulated $\cH$ and turning the new block
to $\cH$. A first block can start in its desired orientation.
\item Merge the two collected lists, left $\cV$ against right $\cH$.
Writing $A_j,B_j$ for equal-key groups gives
$A_0 B_0 A_1 B_1\cdots$. Change the left-origin bands to $\cH$
and the right-origin ones to $\cV$. Move the $B$ groups left in
increasing order over the remaining $A$ groups of smaller or equal key.
\item Undo collection on the new left by reversing an appending
collection, and on the new right by reversing a prepending collection.
These undo the same stable sorts, regardless of their original
implementation. Restore each saved index from its final filling.
\end{enumerate}
Each crossing is a ribbon exchange of Proposition~\ref{prop:ribbon}.
In a strict inversion the larger key is vertical and the smaller
horizontal. In the second part of step 2 the vertical key is at least
as large as the horizontal one. Thus Lemma~\ref{lem:area} applies
in every merge. A pair of blocks meets a bounded number of times.
There are $O_M(b)$ mixed crossings and at most three batches of
index changes per block. Subscripts $M$ on big-O constants allow
dependence on the fixed split. The recursive coefficients will be
counted separately. Keep the runs compressed through a whole merge.
For example, after the changes of filling in step 2, a run in $A_0$
may meet every $B_j$. It is expanded only once, after the last such
meeting. All bands involved in a batch of index changes are expanded
before the batch and compressed again afterwards.

For a bound on corners it suffices to consider the shapes visible
between calls. Each child index operation preserves its endpoints.
Temporary padded shapes inside a child are charged to that child.

\subsection{The two extreme groups}

Put $r=b/N$ and set
\begin{equation}\label{eq:scales}
       Z=\sqrt N\,r^{1/5},\qquad
       L=\sqrt N\,r^{2/5},\qquad W=\sqrt N\,r^{-1/5}.
\end{equation}
Use ceilings for capacities. If $b^8\le N^3$, $b\le Z$ and the direct
$O(b^2)$ adjacent word suffices up to logarithms. Otherwise
\begin{equation}\label{eq:balance}
 \sqrt b\le Z\le b,\quad L\sqrt N=Z^2,\quad N/W=Z,\quad
 W/L\le Z,\quad \sqrt{bW/L}=Z .
\end{equation}

For the general $B_N(b)$ use the preceding algorithm with a modification.
The public bounds on height and width in band $j$ are
$H_j=2^j$ and $V_j=\fl{w/2^j}$. Combine all bands with $V_j\ge Z$
into a single low key, permanently horizontal. Combine all those with
$H_j\ge Z$ into a high key, permanently vertical. The groups are
disjoint since $H_jV_j\le w<Z^2$. Other keys are unchanged.
These fixed orientations agree with all strict inversions, because
a low key is never larger and a high key never smaller. In a collection
a fixed extreme is simply omitted from the turns.

In step 2 there are now two exceptional ties. Just after the first
merge, each pair $A_j,B_j$ is adjacent. Exchange the two low
groups by one horizontal--horizontal operation and the two high groups
by one vertical--vertical operation, as described below. Omit these
two ties from the subsequent moves of the $B_j$. The other ties
use the ordinary rule. In each extreme, split every run into
consecutive pieces of length at most $\cl Z$ using its known length
in the saved filling. Each piece still transforms by its restricted
character. Its parent order will be preserved. Expand again without
keeping a record of the intermediate subdivision into skew strips.

There are at most $2w/Z$ original low runs per block by summing
$H_j$, and at most $2w/Z$ high runs by summing $V_j$. Subdivision
adds at most $w/Z$ pieces per group. Thus there are $O_M(b/Z)$
extreme pieces, and the middle keys have $O_M(Z)$ runs of either
orientation by geometric summation. Middle lengths are at most
$\cl Z$ in either orientation. There are still $O_M(b)$ ordinary
mixed pairs, by Lemma~\ref{lem:area} for middle pairs and
$b/Z\le Z$ for the extremes. Every such pair uses $O(Z)$ records
by its lengths, even in a diagram with many more corners.

\subsection{Cancelling a prefix}\label{sec:virtual}

Consider the horizontal tie, consisting of two groups with a total
of $d\le b$ letters. Denote its actual endpoints by $\kappa,\mu$.
If necessary use the gap completion of Section~\ref{sec:bands}.
The following construction is an application of Lemma~\ref{lem:cut}
to an auxiliary Fourier transform of size $|\mu|$. Almost all of this
transform cancels.

Let $l=\cl L$, and set
\begin{equation}\label{eq:round}
  \lambda_i=l\fl{\mu_i/l},\qquad
  \lambda_i^{(j)}=\min(\mu_i,\lambda_i+j),\quad 0\le j\le l .
\end{equation}
Use an auxiliary image tableau with a fixed prefix ending at $\lambda$
and the normalized alternating vectors of the successive vertical strips
$\lambda^{(j)}/\lambda^{(j-1)}$. Use the given skew interval as the
last $d$ letters of the domain tableau, with any fixed earlier filling
of $\kappa$. These are legitimate vectors at common final shape $\mu$.
The two long prefixes are used only to prove the identity.

Factor the auxiliary grid as $U=VP$, with $V$ just the last rectangle
of the suffix rows against the $d$ domain positions. For a permutation
$g$ of these positions let $R(g)$ be the input right action.
Lemma~\ref{lem:cut} gives
\begin{equation}\label{eq:cancel}
        U R(g) U^\dagger
           = V R_{\mathrm{cut}}(g) V^\dagger,\qquad
        R_{\mathrm{cut}}(g)=P R(g)P^\dagger .
\end{equation}
On the left this is precisely the required skew Young action with
the auxiliary image vector unchanged. On the right the two outside
paths are spectators. The incoming rectangle for $V$ has an old
suffix chain from some $\xi$ to $\kappa$, the active right word
from $\xi$ to $\lambda$, and a table of pending matches. To compute
$V^\dagger$ and $V$ use the mixed cells with the $l$ virtual vertical
strips and the $O_M(b/Z)$ real horizontal pieces. Intermediate
shapes need not equal $\mu$.

At this cut $g$ stably exchanges the two real groups $A,B$ of
lengths $d_A,d_B$. On the pending table this permutes the columns
with their pieces and contributes the sign
\begin{equation}\label{eq:pendingsign}
                     (-1)^{\sum_i n_{iA}n_{iB}},
\end{equation}
where $n_{iA}$ and $n_{iB}$ count their respective hits in suffix
strip $i$. Indeed the order of partners in each negative row changes
by just these inversions. In a positive column the old slots followed
by the ordered distinct partners have no further phase. The active
part of \eqref{eq:ranks} stably exchanges the subsequences of lengths
\[
       d'_A=d_A-\sum_i n_{iA},\qquad d'_B=d_B-\sum_i n_{iB}.
\]
Likewise the active length of each real piece is its full length
less its column sum. None of these lengths depends on the placement
in the signed shuffle. The old suffix chain is unchanged by the
middle action. In the two compressed encodings, \eqref{eq:cancel} reads
\[
       V_{BA}R_{\mathrm{cut}}(g)=R_{\mathrm{out}}(g)V_{AB},
\]
where $R_{\mathrm{out}}(g)$ acts on the real word.

The order of erasure matters. After $V_{AB}^\dagger$ keep the pending
columns in their original order. Compute the active lengths, expand
only the active real pieces and use one instance of
Section~\ref{sec:ordinary} with the original block capacity $w$ and
the original two side capacities. Erase its schedules before releasing
the saved shapes on which they depend. Scatter the output to the
pieces in order $BA$ and recompress. Use the original columns and
full piece lengths to clear the gather and scatter permutations
and then the active lengths. Now apply \eqref{eq:pendingsign}, clear
the sign computation, permute the columns and apply $V_{BA}$.

Even $d'_A+d'_B$ can distinguish terms which interfere. Take
$\kappa=(r)$, $\mu=(m+1)$ with $1\le r<m$, $l>1$ and $l\mid m$.
Then $\lambda=(m)$ and there is one virtual box. The $d=m+1-r$
real letters are symmetric, so group them into one horizontal run
to compute the hit probability. Lemma~\ref{lem:one} gives $X=(-1,m)$
and $Y=(r-1)$, so the star has squared amplitude $p=d/(m+1)$.
The exchange fixes the real word. If the length register survives,
the two return amplitudes $p$ and $1-p$ carry orthogonal labels
$d-1$ and $d$. The return probability falls to $p^2+(1-p)^2$.

Keep the endpoints fixed throughout these operations, using a
separate moving vertex. The auxiliary suffix stays compressed and
returns to its prescribed state, including its phase. The final
unordered real boxes recover the endpoints, so both the suffix and
the saved data can be erased.

\begin{lemma}\label{lem:plateau}
Every shape in the active exchange has $O(Z)$ corners.
\end{lemma}
\begin{proof}
Every such shape $\theta$ is contained in $\lambda$ with
$|\lambda|-|\theta|\le d\le b$. At most $N/W$ rows of $\lambda$
have length greater than $W$. Its shorter positive rows have at most
$W/l$ different lengths. If $d_i$ boxes have been removed from a
plateau, $s$ distinct resulting lengths require at least $\binom s2$
deletions. Sum $1+\sqrt{2d_i}$ over the short plateaus and apply
Cauchy--Schwarz. The bound is
\[
              N/W+W/l+\sqrt{2bW/l}=O(Z)
\]
by \eqref{eq:balance}. This holds for every ordering of the active
letters, including during a change of filling.
\end{proof}

To build or clear the suffix in \eqref{eq:round}, scan $O(\sqrt N)$
plateaus per step. The virtual chain occupies $O(L\sqrt N)=O(Z^2)$
records throughout. By \eqref{eq:balance} the two sweeps, including
vertex moves, cost
\[
      O_M\bigl((Lb/Z)\sqrt N\,D^7\bigr)=O_M(bZD^7).
\]

Only the real pieces are expanded to letters. Each has at most
$\cl Z$ boxes. Its absolute intervals suffice for deletion, regardless of
the number of corners in the ambient diagram. Thus the $O_M(b)$
deletions and their inverses cost $O_M(bZD^6)$ gates in all.
The physical pieces occupy $O_M(b)$ records. Within the active
exchange, Lemma~\ref{lem:plateau} gives the same $O(Z)$ capacity
for every run, so its $O_M(b)$ mixed pairs cost $O_M(bZD^7)$ gates.
Its index changes count as children of the same $B_N(b)$, without
a further same-sign exchange at this level.

For the vertical tie, transpose the expanded skew word and multiply
by the sign of its order relative to lexicographic order of the
original box coordinates. If $J$ is this signed transpose then
$J\rho(g)=\sgn(g)\rho^{\rm t}(g)J$. For an adjacent generator the
diagonal entry negates under content reversal and the two orders in
the off-diagonal term have opposite parity. This proves the identity
also on forced pairs. Apply the horizontal construction in the
transposed coordinates, include $(-1)^{d_A d_B}$ for exchanged
lengths $d_A,d_B$, and use $J^\dagger$ on return. All signs here
can be computed by counting sorting swaps on distinct keys.
\section{Counting gates and qubits}\label{sec:cost}

A count of cells on one input does not yet bound the size of a circuit.
The order of the bands, their lengths, and even the number of runs can
all be in superposition. We spell out the layout used in the count.

\subsection{A circuit for the variable layouts}

\paragraph{Records and conversions.}
In a Fourier call choose a public capacity $C=O(1+\sqrt b)$ covering
the neighboring shapes. In an exchange above the direct cutoff use
$C=O(1+Z)$ for the real conversions and the ordinary mixed pairs,
with a constant covering Lemma~\ref{lem:plateau}. The virtual sweeps
are counted separately. Give each real run of full length $h$ a bank
of $\min(h,C)$ interval records. For a subdivided run use the piece
lengths. A run retains its bank name through the crossings, even
when its position in the word changes.

In each Fourier region compress once at entry and expand once at
exit, as in Section~\ref{sec:grid}. At entry, join the internal
matches to the incident table by the pair of run names. Within
each run, skip outside endpoints and rank the partners in order
of consumption. The table and the two placements recover the old
internal matching, so erase it and the join history. Remove the
signed shuffles by Section~\ref{sec:primitives}. The table and
outside matching still determine the partner ranks and counts.
Clear these before mixing any incident bit. The outside matching
is unchanged.
The joins and shuffles cost $O_M(bD^6)$ gates over the whole region.

Likewise convert once at each end of an ordinary merge. Each
conversion uses at most $b$ full-length slots per side. The slot
order of Section~\ref{sec:storage} depends only on the saved lengths,
even when some positions are pending. There are $O_M(1)$ blocks
and hence $O_M(1)$ merges and batches of changes. In particular,
moving all the $B_j$ in step 2 of Section~\ref{sec:ordinary} takes
one pass. Thus we have $O_M(b)$ deletion steps in all. Separately,
Lemma~\ref{lem:area} and the extreme-group count give $O_M(b)$
crossings.

\paragraph{Ordering the events.}
To specify the schedule, list the bands of each saved shape, expand
their rows or columns by sorted prefix ranks, and enumerate the
$O_M((1+\log b)^2)$ possible band pairs. For every prescribed merge,
expand the products of run counts into the actual pairs using prefix
sums. Sort these pairs by incoming run and then in reverse order
along the suffix it crosses. Within each Fourier region sort first
by run column and then by row in traversal order. The participating
rows of a column form an interval, whose endpoints follow from the
two sorted lists of band keys. Pad the resulting list for the
whole merge or region to a public multiple of $b$. Padding each
band pair to its separate maximum could lose a logarithm. For
example, with $w=2^t$, each $j<t$ admits two equal rectangular
blocks of height $2^{j+1}$ and width $w/2^{j+1}$ giving $w/2$
crossings in the single pair $(j,j)$.

Moving the vertex of Section~\ref{sec:storage} also has a linear
schedule. If a column starts at processed height $a$ and finishes at
$c$, cross $c-a$ preceding rows. Between consecutive crossings step
back across the changed column edge. From its final position pass
$c-a'$ rows to the next column of starting height $a'$. Here $c\ge a'$
by northwest closure. For $e$ cells and $r$ rows, the initial,
intercolumn and final walks telescope to $r+e$ steps. The crossings
and returns within nonempty columns cost at most $2e$ steps. Each
empty column takes one step, giving at most $3e+r+s$ events for
$s$ columns. Each walk expands consecutive ranges. A deletion
requests the run's interval of records and one output slot. Include
the slot index $j$ in the description so the deletion test uses
only a comparison. Thus each description needs an operation type,
a bounded number of intervals of named records and $O(D)$ bits in
all. Generating them from unchanged permutations, lengths and shape
data costs $O_M(bD^4)$ gates. At a virtual cut the unchanged pending
columns determine the active lengths. The ordinary schedule
there is generated afresh from the saved active shapes. Reverse each
such computation before releasing its saved shapes or changing the
pending columns that determined its lengths.

\begin{lemma}[Routing a sequence of operations]\label{lem:routing}
Consider a bank of $s$ records and $e\ge1$ events, each requesting
at most $k$ distinct records. Each request is given by a bounded number
of intervals, independent of mutable payloads. Take $s\ge k\ge1$ by
padding. With $O(D)$-bit names and records and $\log(se+2)=O(D)$, the routing
costs $O((s+ek)D^5)$ gates and $O(sD^4)$ additional live qubits,
apart from the descriptions and the event circuits.
\end{lemma}
\begin{proof}
Divide time into groups of $m$ consecutive events, for the largest
power of two $m\le s/k$. Pad the last group with empty operations.
Within a group bisect the time interval. At a node of $a$ events,
expand at most $ak$ requests and deduplicate their names by sorting.
By a sorted join gather the named records into the first $ak$
positions of the available bank. Both children use this entire prefix,
in time order. Each covers $a/2$ events and can therefore gather its
own union into $ak/2$ positions. Only the capacity halves. The two
unions may even coincide with the parent's union.

At a leaf move the requested records into clean operand slots in the
prescribed order, apply the operation, and swap back. Unrequested
records are never used as zero padding. Unused operand slots are blank
on the ideal output. On return from a node reverse only the gathering
swaps and their control computation. The names are unchanged, so any
record shared by the two halves retains its update for the second half.

The root scans $s<2mk$ records. Every other node of $a$ events scans
$2ak$ records. At each depth the sum of available bank lengths is
$O(mk)$, with $O(D^4)$ gates per record allowing for interval
expansion. There are $O(D)$ depths and $\cl{e/m}$ groups, so the gate
bound follows from $\cl{e/m}mk\le ek+s$. Recompute request lists
one group at a time. The array lengths on a live path sum to at most
$s+mk+mk/2+\cdots\le3s$, giving the space bound. Since the switches
use only unchanged control data the proof applies by direct sum to
superposed schedules.
\end{proof}

\paragraph{A common circuit at the leaves.}
It remains to pay for the operation selected by each description.
Keep the moving vertex on dedicated wires. For each phase take the
fixed list of operations possible in that phase, including both
orientations and inverses as needed. A grid sweep uses cells and
vertex moves, a merge uses ribbon exchanges, and a conversion uses
only deletions or their inverses. Run every circuit on the list
at each leaf, with capacity $C$, controlled by the unchanged
operation type. An empty event disables the entire list. The test
on the remaining count is internal to a deletion and never selects
an address. Recursive calls have separate public positions.

The list has constant length. An extra control on a Clifford+$T$
gate costs a constant number of gates with reusable clean scratch.
For a controlled $T$, apply $T$ to the computed conjunction and
uncompute it. A controlled CNOT is a Toffoli. For a controlled
Hadamard conjugate a controlled $Z$ by a rotation about $Y$ through
$\pi/4$, obtained up to a cancelling phase by Clifford conjugation
of $T$. Thus a leaf costs $O(CD^7)$ gates and $O(CD^6)$ scratch
qubits even when the selected operation is in superposition.
For a conversion the gate count per leaf is $O(CD^6)$.

Including the final incomplete group gives at most $e+m$ leaves.
By Lemma~\ref{lem:routing}, with $k=O(C)$, the cost including the
descriptions and bank is bounded by
\[
\begin{aligned}
 &O\bigl((s+e)CD^7+(s+ek)D^5\bigr) &&\text{gates},\\
 &O\bigl(sD^4+eD+CD^6\bigr) &&\text{live qubits}.
\end{aligned}
\]
Take $s,e$ to be public multiples of $b$ depending only on $M$.
Keep the bank and the descriptions across groups.
Expanding all $ek$ requests at once could exceed
the space bound.

\paragraph{The two exceptional exchanges.}
Run them in succession. For each virtual sweep use a fixed rectangle
with $\cl L$ rows of capacity $O(\sqrt N)$ and $O_M(b/Z)$ real
columns of capacity $\cl Z$. Its traversal fixes the addresses even
for empty pieces. The pending table has $O_M(Lb/Z)$ bits, which fit
in $O_M(Z^2)$ space since $L\le Z$ and $b\le Z^2$. Scanning the table
for the column sums and \eqref{eq:pendingsign} fits in $O_M(bD^4)$
gates. At the cut return to the real capacity $C=O(1+Z)$, as in
Section~\ref{sec:virtual}. Gather and return the active subwords by
sorting. For public side lengths $b_1,b_2$ pad each side separately
to its own length with blank slots. These add no boxes to the active
shapes. Empty choices execute the same schedule.

\subsection{Local charges}

At each rank in \eqref{eq:rankcost}, a bounded number of scans through
the parent word suffices to gather the interval and calculate the
parameters in \eqref{eq:ranks}. Including the uniform digits of
the extraction costs $O_M(bD^6)$ gates per rank. There are
$O(1+\log b)$ ranks per batch, hence $O_M(bD^7)$ additional gates.
Uncompute the controls after use from the saved data or the
transported matching. Release the temporary
arrays at each rank before proceeding to the next. In particular the
parent retains no copy of a child's pre-action tableau.

The following table gives bounds excluding recursive calls, with
$D$ the same root precision parameter throughout. For $B_N(b)$ the
two virtual rectangles and the ordinary merges of their active words
are included, but the extractions within those merges are counted
as children.
\[
\begin{array}{lcc}
\toprule
\text{Operation}&\text{Gates}&\text{Live qubits}\\
\midrule
 F(b)&O_M(b^{3/2}D^7)&O_M(bD^6)\\
 B_N(b)&O_M(bZD^7)&O_M(Z^2D^6)\\
 G_N(b),\ P_N(b)\text{ bisections}&O(bD^6)&O(bD^6)\\
\bottomrule
\end{array}
\]
The bisection allowance includes the $O(bD^5)$ gates for the switches
and their controls. The ordinary phases reuse their scratch, giving
$O_M(bD^6)$ live qubits since $C=O(b)$. In a virtual sweep the
compact chain and the moving vertex use $O_M(Z^2D)$ bits.
The $O(\sqrt N D^6)$ scratch of one cell fits since
$\sqrt N\le L\sqrt N=Z^2$. Below the direct cutoff
$b^2\le bZ\le Z^2$, so even the full switch history of a direct
adjacent sort fits.
For widths $b<M$ take direct bases throughout. The finitely many
Fourier bases may, for example, be implemented by two-level rotations
of the real matrix \eqref{eq:fourier}, controlled on the retained
size. Their constants depend only on $M$. They can also be generated
by the one-column construction of Lemma~\ref{lem:cut}. Use the empty
identity at size zero. All circuit patterns depend on capacities and
precision alone. Inactive children receive size zero or an identity
permutation, without adding a control to every gate of every descendant.

\subsection{A simultaneous induction}\label{sec:contract}

Take $M=2^{70}$, $q=6/5$, and give calls the weights
\begin{equation}\label{eq:weights}
 \begin{aligned}
 W(F(b))&=4b^{3/2}, & W(P_N(b))&=N^{3/10}b^q,\\
 W(G_N(b))&=N^{3/10}b^q/20, &
 W(B_N(b))&=N^{3/10}b^q/100 .
 \end{aligned}
\end{equation}
Each invocation of an adjoint counts separately. We verify that the
sum of child weights is at most $39/40$ of its parent.

\paragraph{Stable exchange.}
For each block, saving and restoring use four extractions. Three
batches of changes cost at most $3\cdot2\cdot6$ more in units of
$w^q$ by \eqref{eq:rankcost}. This gives $40$ for each child type.
Count the primary exchange and both active exchanges, even if some
are empty. The number of block slots per exchange times $w$ is at
most $b+2w$. A Fourier child of capacity $v\le w$ weighs at most
$4(v/N)^{3/10}\le4/1024$ times the corresponding action child.
Since $w/b\le1/M$, the fraction is at most
\[
  100\cdot120(1+2/M)(1+4/1024)M^{-1/5}<0.736.
\]
The floor in $w$ is why we bound the product of the number of slots
and $w$ rather than the number of slots alone.

\paragraph{Fourier transform.}
Each block turns once, so the corresponding charge is $4+2\cdot6=16$
per child type. There are two axes and the ambient area cap of an
action is $2b$. Using $2^{3/10}<5/4$ and $v^{3/2}\le b^{3/10}v^q$,
the fraction including the two full-width undoings is at most
\[
       \frac{2(5/4)}4
       +2\cdot16(1+1/M)\bigl(1+(5/4)/4\bigr)M^{-1/5}<0.628 .
\]
Only a Fourier parent can call a full-width permutation action.

\paragraph{Bisections.}
Above the base the larger child has relative size at most $0.51$.
The two relative $q$ powers sum to at most $0.51^{1/5}<7/8$.
A permutation adds two gathers of its own width, costing $2/20$.
A gather adds an exchange of relative width at most $0.51$, costing
at most $(20/100)0.51^q<1/10$. These bounds give $39/40$ in both
cases. In particular the proof of \eqref{eq:short} does not invoke
a Fourier bound for the same width.

\subsection{Precision and the final count}\label{sec:precision}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For the ideal action use induction in width and, at equal width, in
the order exchange, gather, permutation, Fourier transform.
Lemma~\ref{lem:index} and stable transport justify every restoration.
Proposition~\ref{prop:ribbon} handles the mixed exchanges and
\eqref{eq:cancel} the exceptional ones. The bisections are identities
of permutations. For the Fourier step, the two regions of
Section~\ref{sec:bands} implement the original cut maps in their
respective bases by Theorem~\ref{thm:minor}. Their product with the
index changes and the two final relabelings is \eqref{eq:fourier}
by Lemma~\ref{lem:cut}.

The total weight over the entire circuit tree is at most
$4n^{3/2}/(1-39/40)=160n^{3/2}$. Each positive-capacity call weighs
at least $1/100$. In each call let $R\ge1$ be a public upper bound
on its local approximation slots. Set the tolerance per slot to
\begin{equation}\label{eq:precision}
       2^{-\cl{\log_2(1/\eps)}-15-\cl{(3/2)\log_2 n}-\cl{\log_2 R}} .
\end{equation}
A slot may be a whole exterior transform, a single strip deletion,
a generator, a uniform digit, or a direct base. Count each controlled
Young switch, forward or inverse, as a generator slot. Internal
amplification and its cleanup belong to the exterior slot. The same estimate for
a strip deletion follows from its mass formula and a sum of the
binary-tree rotation errors. Count every variant at every padded
leaf, all masked slots and both directions whenever both occur.
There are $O_M(b)$ leaf slots, $O_M(b(1+\log b))$ uniform digits
including the rank calls, and at most $O(b^2)$ adjacent generators
even in a direct sort. Count a finite Fourier base as one slot.
Thus $R=O_M((b+1)^2)$ suffices independently of precision. The $L$ of
Proposition~\ref{prop:exterior} and the corresponding arithmetic
width parameters are $O(D)$.

Replace slots in a telescoping sum with the ideal operations earlier
in time and physical unitaries later in time. Each difference is then
evaluated only on its promised input. For an ideal isometry $V$ with
physical implementation $\widehat V$, the error of $\widehat V^\dagger$
on $Vx$ is $\|Vx-\widehat Vx\|$. This justifies the same allocation
on inverse slots. All estimates are operator bounds with auxiliary
registers included, so they also hold with an unchanged reference.
With at most $16000 n^{3/2}$ calls, \eqref{eq:precision} gives total
error at most $(16000/2^{15})\eps<\eps/2$. Expanding the difference
of the two isometric channels on an arbitrary input and tracing out work costs
at most twice this error in diamond norm.

Every local gate count in the table is at most a fixed constant
times its weight times $D^7$. Summation gives the gate bound. Siblings
reuse workspace. A waiting parent keeps its current word, saved
indices and controls, and any compact suffix and pending table.
It needs neither a previous child's scratch nor the histories of
earlier ranks. At width $b$ the memory of a waiting parent or current
call is bounded by $c_M(2n)^{3/5}b^{2/5}D^6$ for a common constant
$c_M$, since $N\le2n$ and $Z^2=N^{3/5}b^{2/5}$. The longest chain
at one width is $F,P,G$. Each strict decrease takes the width to at
most $0.51$ times its previous value. Thus along any live path the
qubit count is at most
\[
       3c_M 2^{3/5} nD^6 \sum_{j\ge0} 0.51^{2j/5}
                    <21c_M nD^6 .
\]

Finally the generator takes $n$ and $\cl{\log_2(1/\eps)}$ as
integers. The public capacities determine the sorting networks,
loop lengths and child calls. A first pass over the local loops
counts the slots for $R$ without expanding their rotation circuits
or descending into children. The second emits the circuits, visiting
each child in turn. Cutoffs and rounded capacities are determined
by comparisons of fixed integer powers. Synthesis of the public
binary angles takes polynomial time in $D$ per word \cite{sk}.
In the finite-precision
recursion of~\cite[\S4.3, pp.~38--40]{mw}, five recursive calls
emit gates and one computes an approximation without emitting gates.
Since the number of correct bits grows by a factor $3/2$ up to an
additive constant, the word length for $p$ bits is
$O(p^{\log_{3/2}5})=O(p^4)$ as used in Section~\ref{sec:primitives}.
The classical time to emit the circuit with wire indices is
$n^{3/2}\poly(D)$.
\end{proof}

\newpage
\section{Discussion}

The two square roots in the comparison with~\cite{rrz} have different
origins. In one-letter induction the square root is the cost of
amplifying a small overlap. In the batched circuit it bounds the
number of independent corners at a crossing. Staircase diagrams show
that this latter count can actually be of order $\sqrt n$.
This observation alone says nothing about the gate complexity of
several consecutive crossings taken together.

The logical resource estimates in~\cite[Appendix~B]{rrz} count
Toffoli-class gates and list fixed-angle rotations separately. A
comparison at a particular $n$ would require the corresponding counts
for the recursive circuit at the same accuracy. Theorem~\ref{thm:main}
only bounds the asymptotic cost. The identities underlying the
construction are exact, and the finite-gate circuits are approximate.

\paragraph{Preparation and verification.}
OpenAI's Codex was used extensively in developing the arguments,
writing the manuscript, and preparing computational checks.
Parts of the algebra, including the ordinary sweep and signed minor
identities, have also been formalized in Lean. The proof above is
a mathematical argument. The end-to-end gate and space bounds have
not been formally verified, and the complete recursive circuit has
not been synthesized or independently reviewed.

\end{document}